\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{link}{RGB}{26,73,93}
\usepackage[unicode,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Inverse Erd\H os--Fuchs estimates and extremal gaps in additive sequences},
  pdfsubject={Additive representation functions and gaps},pdfauthor={Yago García-Argüelles}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\numberwithin{equation}{section}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\I}{\mathcal I}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\eps}{\varepsilon}
\newcommand{\M}{\mathcal M}
\newcommand{\calE}{\mathcal E}
\newcommand{\ssec}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\gapwt}{\sum_{a_{i+1}\le 2X}\frac{g_i^4}{a_{i+1}}}
\newcommand{\Fr}{\frac{\mathrm dt}{2\pi}}
\allowdisplaybreaks[1]
\title[Inverse Erd\H os--Fuchs estimates and extremal gaps]
{Inverse Erd\H os--Fuchs estimates and extremal gaps\\ in additive sequences}
\author{Yago García-Argüelles}

\begin{document}
\begin{abstract}
How often can a sequence have long gaps if its cumulative number of
unordered pair sums stays close to a linear function?
We bound a weighted fourth moment of the gaps by the exponentially
weighted mean square of the representation error. Conversely, up to
constant factors, the fourth-moment and length constraints suffice to
prescribe lists of long gaps on every dyadic interval simultaneously.
A fourth-power estimate for the counting error on disjoint intervals
also controls clustering. The gaps can be flanked by runs of consecutive
odd integers that attain the corresponding frequency bound.
If the root mean square error through $X$ is $O(X^{1/4})$, the sharp
individual gap exponent is $5/8$. For a fourth or higher finite mean
of order $O(X^{1/4})$ it is $4/7$. At the pointwise error scale
$X^{1/4}\sqrt{\log X}$ we attain gaps of order
$X^{4/7}(\log X)^{2/7}$ even with nonnegative error, odd positive
terms and a prescribed frequency of equality at selected terms.
\end{abstract}
\maketitle

\section{How many long gaps can a small error allow?}\label{sec:intro}

Let $0=a_0<a_1<\cdots$ be integers. For real $x\ge0$ and integers $n\ge0$ put
\[
 N(x)=\#\{i:a_i\le x\},\qquad
 R(n)=\#\{(i,j):0\le i\le j,\ j>0,\ a_i+a_j\le n\}.
\]
Thus $N$ includes zero, a diagonal pair counts once, and only $(0,0)$
is omitted. Write
\[
 D(n)=R(n)-n,\qquad g_i=a_{i+1}-a_i,\qquad
 Q(X)=\sum_{n\ge0}D(n)^2e^{-n/X}.
\]
We ask what a bound on $D$ forces on the distribution of the $a_i$.
No sign condition, covering property or rule for choosing the sequence
is assumed. The distinction between an average and a pointwise bound
will be essential.

Put $\alpha=\sqrt{8/\pi}$, $d=1/(2\sqrt2)$ and
$v(n)=N(n)-\alpha\sqrt n+d$.
The shift $d$ compensates for the diagonal.

\begin{theorem}[Inverse estimate]\label{th:inverse}
For every real $X\ge1$, uniformly in the sequence,
\begin{equation}\label{eq:inv}
 \left(X+\sum_{n\ge0}v(n)^2e^{-n/X}\right)^{3/2}
 +\sum_{n\le2X}\sqrt{n+1}\,|v(n)|^3
 +\gapwt\ \ll\ Q(X).
\end{equation}
The same estimate holds with $v(n)$ replaced by the exact discrepancy
$e_n$ of \eqref{eq:exact}. The constants are absolute.
\end{theorem}

In particular the number of completed gaps of length $>H$, for any
$H>0$, satisfies
\begin{equation}\label{eq:tail}
 \#\{i:a_{i+1}\le2X,\ g_i>H\}
 \ll \min\{X/H,\ XQ(X)/H^4\}.
\end{equation}
Indeed, their lengths sum to at most $2X$, and each contributes more
than $H^4/(2X)$ to the fourth moment. A bound for the largest gap
alone gives no such decay in frequency below its cutoff.

There is a common bound for gaps and clusters. For every finite
family of disjoint intervals $(s,t]\subset[0,2X]$ we will show that
\begin{equation}\label{eq:var}
 \sum_{(s,t]} s\left|N(t)-N(s)-\alpha(\sqrt t-\sqrt s)\right|^4
 \ll Q(X).
\end{equation}
In particular, on disjoint intervals of length at most $\sqrt X$
in $[X,2X]$, with populations $k_j$, we have
$\sum k_j^4\ll Q(X)/X$. Indeed the comparison mass of each
interval is at most $\alpha/2<1$.

For $2\le p<\infty$ put
\[
 M_p(X)=\left(X^{-1}\sum_{0\le n\le X}|D(n)|^p\right)^{1/p},
 \qquad M_\infty(X)=\max_{0\le n\le X}|D(n)|.
\]
Use a positive function $\Lambda$ on $[2,\infty)$ satisfying
\begin{equation}\label{eq:env}
 \Lambda(X)=o(X),\qquad \Lambda(2X)\ll\Lambda(X),\qquad
 \Lambda(X)/X^{1/4}\ \text{is eventually nondecreasing}.
\end{equation}
This includes $X^\beta$ for $1/4\le\beta<1$ and the pointwise
scale $L(X)=X^{1/4}\sqrt{\log X}$. The conditions
\[
 M_2(X)\ll\Lambda(X)\qquad\text{and}\qquad
 Q(X)\ll X\Lambda(X)^2
\]
are equivalent as growth bounds at all large $X$. One direction
uses the terms through $X$, the other summation over $[jX,(j+1)X)$,
since doubling gives at most polynomial growth in $j+1$.
Theorem~\ref{th:inverse} precludes any smaller power than $1/4$
in the first condition. Implied constants involving an envelope may
depend on it and on the fixed parameters of the hypotheses.

\begin{theorem}[Simultaneous gaps]\label{th:profile}
For each sufficiently large power of two $X$
give a finite list of real numbers $H\ge\sqrt X$, with repetitions
allowed. Suppose that on each such scale
\begin{equation}\label{eq:profile}
 \sum H\le\eps_0 X,\qquad \sum H^4\le C X^2\Lambda(X)^2
\end{equation}
for a sufficiently small absolute $\eps_0>0$ and a fixed $C$.
One sequence with $M_2(Y)\ll\Lambda(Y)$ realizes all the lists.
For each entry $H$ it has a distinct consecutive gap with both
endpoints in $[X,2X]$ and length in $(H,C_0H]$, where $C_0$ is
absolute. All its positive terms can be odd. Moreover the gap
can be flanked on each side by $2\lceil H/\sqrt X\rceil$
consecutive odd integers in the sequence. These runs can be taken
disjoint over all requests.
\end{theorem}

The constraints in \eqref{eq:profile} are necessary up to constants
by disjointness and Theorem~\ref{th:inverse}. No positions or intervening
gaps are prescribed. In particular, at one freely chosen threshold
$\sqrt X\le H_X\le \sqrt{X\Lambda(X)}$ on each scale, a single sequence
can have
\begin{equation}\label{eq:attain}
 \gg \min\{X/H_X,\ X^2\Lambda(X)^2/H_X^4\}
\end{equation}
gaps longer than $H_X$ in each interval. Take a small constant times
this number of copies, rounded up. The rounding is harmless since
$H_X=o(X)$. At $\Lambda(X)=X^{1/4}$ this gives order $\sqrt X/u^4$ gaps
longer than $u\sqrt X$ for any one choice $1\le u\le X^{1/8}$
per scale. Attaining a fixed fraction of this bound at every threshold
is impossible. The optimal common fraction has order $1/\log X$. Write
\[
 T_X(u)=\#\{i:X\le a_i<a_{i+1}\le 2X,\ g_i>u\sqrt X\}.
\]

\begin{corollary}[Simultaneous thresholds]\label{co:simultaneous}
If $M_2(X)\ll X^{1/4}$, then
\[
 \inf_{1\le u\le X^{1/8}} u^4 T_X(u)\ll\frac{\sqrt X}{\log X}.
\]
Conversely, a single sequence with $M_2(X)\ll X^{1/4}$ and all
positive terms odd satisfies, for every sufficiently large real $X$,
\[
 T_X(u)\gg\frac{\sqrt X}{u^4\log X}
 \qquad(1\le u\le X^{1/8}).
\]
\end{corollary}

For clusters, suppose $M_2\ll\Lambda$ and $1\le K\le\sqrt{\Lambda(X)}$.
The number of disjoint intervals of length at most $\sqrt X$ in
$[X,2X]$ containing at least $K$ terms apiece is
\begin{equation}\label{eq:clusters}
 \ll\min\{\sqrt X/K,\ \Lambda(X)^2/K^4\}.
\end{equation}
Use $N(2X)\ll\sqrt X$ and \eqref{eq:var}. For the former count all
pairs of those terms by $4X$ and use the bound for $Q(X)$ on
$[4X,5X]$. One sequence attains this order for a freely chosen $K$
per scale. Take $H_X=K\sqrt X$ in \eqref{eq:attain} and use the
flanking runs, of length $O(K)=o(\sqrt X)$.

The same example can exhibit many terms just after the gaps.
For $U\ge0$ let $\mathcal P(X,H,U)$ count the distinct terms
$a_j\in[X,2X]$ such that $0\le a_j-a_{i+1}\le U$ for some
$g_i>H$. Thus a right endpoint counts and repetitions do not.

\begin{corollary}[Terms following long gaps]\label{co:follow}
Assume $M_2\ll\Lambda$, let $\sqrt X\le H\le\sqrt{X\Lambda(X)}$,
and put $W=\min\{X/H,X^2\Lambda(X)^2/H^4\}$. Then
\begin{equation}\label{eq:follow}
 \mathcal P(X,H,U)\ll
 \min\{\sqrt X,\ W(1+U),\ W(H+U)/\sqrt X\}.
\end{equation}
For one freely chosen $H$ per large dyadic scale, a single sequence
attains this order for every $U\ge0$ simultaneously.
\end{corollary}

\begin{theorem}[Individual gaps]\label{th:power}
For $2\le p\le\infty$ put
\[
 r_p=\min\left\{\frac1{3/2+1/p},\frac47\right\},\qquad
 K_p(X)=X\big(\Lambda(X)/X\big)^{r_p},\qquad 1/\infty=0.
\]
If $M_p(X)\ll\Lambda(X)$, then
\[
 N(x)=\alpha\sqrt x+O(K_p(x)/\sqrt x),\qquad g_i\ll K_p(a_i)
 \quad(i\to\infty).
\]
For each $p<\infty$ both orders are attained along unbounded
subsequences by one example with odd positive terms. A single
example works for all $4\le p<\infty$ and also for $p=\infty$
when $\Lambda\gg L$.
\end{theorem}

For $\Lambda(X)=X^\beta$, $1/4\le\beta<1$, we have $K_p(X)=X^\theta$,
where
\begin{equation}\label{eq:theta}
 \theta=\max\left\{
 \frac{\beta+1/2+1/p}{3/2+1/p},\ \frac{3+4\beta}{7}
 \right\}.
\end{equation}
The first expression dominates for $p<4$, the second for $p>4$.
At $\beta=1/4$ the exponents for $p=2,3,4$ are $5/8$, $13/22$ and
$4/7$. We make no existence assertion under the critical pointwise
bound $D(n)=O(n^{1/4})$.

For the logarithmic allowance $\Lambda=L$ and $p=\infty$, write
\[
 H(x)=x^{4/7}(\log x)^{2/7}=K_\infty(x),\qquad V_0(x)=H(x)/\sqrt x .
\]
Extend $L,H,V_0$ constantly to $[0,2]$. Call $a_i>0$ a
\emph{contact} if $D(a_i-1)=D(a_i)=0$. Under $D\ge0$ it suffices
that $D(a_i)=0$, since $(0,a_i)$ arrives there.

\begin{theorem}[Pointwise error and contacts]\label{th:log}
Suppose $M=\limsup_{n\to\infty}|D(n)|/L(n)<\infty$. Write
\[
 G=\limsup_{i\to\infty}g_i/H(a_i),\qquad
 \Delta=\limsup_{x\to\infty}|N(x)-\alpha\sqrt x|/V_0(x).
\]
Then $G\le4\Delta/\alpha$ and $\Delta\ll M^{4/7}$, with an absolute
constant. If $D(n)/L(n)$ has a finite limit, $G=\Delta=0$.

Conversely, for each $u>0$ and $c_0>0$ there is a sequence with
$D(n)\ge0$ for every $n$, all positive terms odd, $M<\infty$, $G=u$ and
\begin{equation}\label{eq:extrema}
 \limsup_{x\to\infty}\frac{N(x)-\alpha\sqrt x}{V_0(x)}
 =-\liminf_{x\to\infty}\frac{N(x)-\alpha\sqrt x}{V_0(x)}
 =\frac{\alpha u}{4}.
\end{equation}
It can be chosen to have $c_0L(x)+O(1)$ contacts through $x$ and a
contact in every $[x,x+C x/L(x)]$ for large $x$. Alternatively it
can have $D(n)\asymp L(n)$ eventually, with $M\ll1+u^{7/4}$ uniformly
in $u$.
\end{theorem}

Thus the coefficient $4/\alpha$ relating the two limsups is exact.
Among sequences with $M\le B$ the supremum of $G$ has order
$B^{4/7}$ as $B\to\infty$, even with the sign and parity restrictions
and any fixed contact rate $c_0$ (see Section~\ref{sec:contacts}).
The best numerical constant at fixed $B$ is a separate question.
Theorem~\ref{th:profile} concerns mean-square control. We do not assert
that \eqref{eq:tail} can be saturated at the individual scale of
Theorem~\ref{th:log} under its pointwise hypothesis.

\ssec{Prior work}
Erd\H os and Fuchs \cite{EF} treated the three conventions for
pairs. For labelled pairs, Montgomery and Vaughan \cite{MV}
proved a weighted lower bound for short increments of the error,
implying the fourth-root obstruction. See also Chen and Tang
\cite{CT} on sharp cutoffs and Yan \cite{Yan} on higher powers.
Cao-Labora, Ru\'e and Spiegel \cite{CRS} treat weakly and strictly
increasing tuples. The companion manuscript \cite{Mon} deals with
the optimal error exponent for monotone tuples. In particular its
binary case already gives the lower bound $Q(X)\gg X^{3/2}$ and
examples of this order. A related manuscript \cite{Cut} uses
local close-pair counts to bound the error from below at sharp
cutoffs. Here the error controls both empty and crowded intervals
and we ask which such configurations can be realized.

A converse in the sense of Ruzsa \cite{Ruzsa} constructs a set with
small error. For labelled pairs Yang and Zhao \cite[Theorem~1.1 and
(1.4)]{YZ} improved $O(n^{1/4}\log n)$ to $O(L(n))$ with main term
$\pi n/4$. We adapt their reflection of adjacent sampling cells.
For higher-fold constructions see \cite{DP,YG}. Simple rescaling
of a labelled count does not remove a diagonal of order $\sqrt n$.

Our closest predecessors concern Rosen's sequence \cite[p.~71]{E77}.
The public note \cite{Davis} proves the truncated mean-square
comparison with remainder $O(X)$ and the individual $4/7$ exponent
for that sequence. Its weighted supremum estimate already implies
the logarithmic power in $H$. We use its separation of the linear
and quadratic terms. Budnitz \cite{Bud} gives bounds for Fourier
mass and close pairs without the greedy rule.
A public note by \texttt{@ksepehr} \cite{LTS} announces the
unweighted fourth-moment bound
$\sum_{a_{i+1}\le T}g_i^4\ll T(T+Q(T/2))$ for Rosen's sequence.
Related public calculations there include cubic and centered
spectral estimates. We make no priority claim for these special
cases. We give an independent proof for arbitrary sequences using
a comparison with two geometric kernels, and study how far the
resulting restrictions can be reversed.

Under $D\ge0$, requiring every positive term to be a contact
characterizes Rosen's greedy rule \cite[Theorem~2]{Bud}. Indeed,
before the next term $a$ the earlier terms suffice, whereas at $a$
their pairs fall short by one. Conversely the first shortfall is
one and adding $a$ brings equality. Our prescribed contacts form
a vanishing proportion of the terms. Oddness enforces exclusion
of positive sums, a property also tested in \cite{Odd}, but Rosen's
sequence itself contains $24$. None of these constructions decides
the greedy problem.

\section{An inverse estimate on a circle}\label{sec:analytic}

All circle integrals use $z=re^{it}$ and normalized measure $\Fr$,
$-\pi\le t\le\pi$. Write $w=1-z$. The difficulty with recovering an
analytic function from its square is that it may be near $-1$ where
its square is near $1$. Positivity at just one interior point suffices
for the following weighted estimate.

\begin{lemma}[Two geometric kernels]\label{le:poles}
Let $A$ be analytic in the unit disk with real Taylor coefficients,
$0<r<1$, $A(r^2)\ge0$. If $f=A-1$, $E=A^2-1$ and
$W_q=|w(1-qz)|^{-2}$, then
\begin{equation}\label{eq:poles}
 \int |f|^2W_q\le \tfrac72\int |E|^2W_q\quad(0\le q\le r),
 \qquad
 \int\frac{|f|^2}{|w|^4}\le14\int\frac{|E|^2}{|w|^4}.
\end{equation}
\end{lemma}

\begin{proof}
The identity $|E|^2=(|A|^2-1)^2+4(\Im A)^2$ gives
$|f|^2-\Re(f^2)=2(\Im A)^2\le |E|^2/2$.
For any analytic $P$ in the disk, geometric series give
$\int P(z)|1-az|^{-2}=P(ar^2)/(1-a^2r^2)$ for $0\le a\le1$.
Since
\[
 |1-qz|^2=q|w|^2+(1-q)(1-qr^2),
\]
partial fractions yield
\[
 (1-q)(1-qr^2)\int f^2W_q
 =\frac{f(r^2)^2}{1-r^2}-q\,\frac{f(qr^2)^2}{1-q^2r^2}
 \le\frac{E(r^2)^2}{1-r^2}.
\]
Both values of $f$ are real and $A(r^2)+1\ge1$. Apply
$|P(r^2)|^2\le(1-r^2)^{-1}\int|P|^2$, by Cauchy--Schwarz on the
coefficients, to $P=E/(w(1-qz))$. The contribution of $\Re(f^2)$
is at most $(1-qr^2)/(1-q)\le3$ times $\int|E|^2 W_q$.
For the second inequality use $q=r$. The ratio $|1-rz|/|w|$
lies between $(1+r^2)/(1+r)$ and $1+r$, by the same identity.
The ratio of the two extremes is at most two.
\end{proof}

Set $r=e^{-1/(2X)}$ henceforth and define
\[
 F(z)=\sum_{i\ge0}z^{a_i},\quad
 g(z)=\sum_{n\ge0}D(n)z^n,\quad
 F_*(z)=\sqrt2\,w^{-1/2}-d,\quad V(z)=\frac{F(z)-F_*(z)}w .
\]
All roots are given by the binomial series, positive on the real
radius. These series and their products converge absolutely on
every smaller closed disk. With $c_n=4^{-n}\binom{2n}{n}$,
\begin{equation}\label{eq:exact}
 m_n=\sqrt2(2n+1)c_n-d,\qquad
 e_n=[z^n]V=N(n)-m_n=v(n)+O((n+1)^{-1/2}).
\end{equation}
For the central-binomial model see also S\'andor \cite{San}.
Indeed $\sum_{j=0}^n c_j=(2n+1)c_n$, and the Wallis bounds
\[
 \frac{2n+1}{2n+2}\,\frac\pi2\le
 \frac1{(2n+1)c_n^2}\le\frac\pi2
\]
give $\alpha\sqrt n\le m_n+d\le\alpha\sqrt{n+1}$. We will also use
\begin{equation}\label{eq:increments}
 \frac1{2\sqrt n}\le m_n-m_{n-1}=\sqrt2\,c_n
 \le\min(3/4,2/\sqrt n)\qquad(n\ge1).
\end{equation}
The recursion $c_{n+1}/c_n=(2n+1)/(2n+2)$ makes
$n c_n^2$ increasing and $(n+1)c_n^2$ decreasing.

\begin{proposition}\label{pr:norm}
With $Z^2=\int |V|^2$ one has uniformly for all large $X$
\begin{equation}\label{eq:norm}
 (X+Z^2)^{3/2}\ll Q(X)
 \asymp \int\left(\frac{|V|^2}{|w|}+|w|^2 |V|^4\right).
\end{equation}
\end{proposition}

\begin{proof}
The number of all weakly increasing pairs through $n$ is
$R(n)+1=n+1+D(n)$. Doubling it gives the labelled count plus
$N(n/2)$, so
\begin{equation}\label{eq:pair}
 F(z)^2+F(z^2)=2/w+2wg(z),\qquad \int|g|^2=Q(X).
\end{equation}
The residual of the model is
\[
 R_0=F_*^2+F_*(z^2)-2/w
   =d^2-d+\frac{\sqrt w}{\sqrt{1+z}(\sqrt2+\sqrt{1+z})}.
\]
Here $-2\sqrt2\,d+1=0$ cancels the leading diagonal term. The
root of $1+z$ has positive real part, and
$|R_0/w|^2\ll |1-z|^{-2}+|1+z|^{-2}$. Its integral is $O(X)$.

Apply Lemma~\ref{le:poles} with $A=(F+d)\sqrt{w/2}$.
Then $f=w\sqrt{w/2}\,V$ and
\begin{equation}\label{eq:key}
 \frac E{w^2}
 =\frac{\sqrt2\,V}{\sqrt w}+\tfrac12 w V^2
 =g+dV-\tfrac12(1+z)V(z^2)-\frac{R_0}{2w}.
\end{equation}
Let $U^2=\int |E/w^2|^2$.
The second inequality of \eqref{eq:poles} controls the integral
of $|V|^2/|w|$ by $28U^2$. The first equality in \eqref{eq:key}
then controls $\int |w|^2|V|^4$ by $O(U^2)$. The reverse estimate
is immediate. Since $\int|V(z^2)|^2\le Z^2$ by Parseval,
\[
 U^2\ll Q(X)+Z^2+X,\qquad Q(X)\ll U^2+Z^2+X.
\]

For $0<T\le1$, split at $|w|=T$. On the larger arc use
Cauchy--Schwarz and
$\int_{|w|>T}|w|^{-2}\le4\int|1-(1-T)z|^{-2}\le4/T$.
We obtain
\[
 Z^2\ll TU^2+U/\sqrt T .
\]
Taking $T=(1+U^2)^{-1/3}$ gives $Z^3\ll1+Q(X)+Z^2+X$.

To absorb the last two terms we use integrality. Put
$k=\lfloor\sqrt X/4\rfloor$. For $16k^2\le n<32k^2$ the increment
$m_{n+k}-m_n$ is between $1/12$ and $1/2$ by \eqref{eq:increments}.
Thus $e_n^2+e_{n+k}^2\ge1/288$. Each index occurs at most twice
and all lie below $3X$. Since $Z^2=\sum e_n^2e^{-n/X}$, this gives
$Z^2\gg X$. Thus $1+X+Z^2=o(Z^3)$ uniformly and $Z^3\ll Q(X)$.
Also $Z^2\le2\int |V|^2/|w|\ll U^2$, which proves the reverse
comparison in \eqref{eq:norm}.
\end{proof}

Both terms of the norm in \eqref{eq:norm} have a discrete meaning.
The first is the weighted sum of squares of $\sum_{j=0}^n c_j e_{n-j}$.
The second is the same sum for the first differences of
$\sum_{j=0}^n e_j e_{n-j}$, using zero at $-1$.
The same quadratic expression enters the proof of the second
exponent in \eqref{eq:theta}.

\section{Moving averages and gaps}\label{sec:windows}

For $h\ge1$ an integer put $U_h(z)=(1+\cdots+z^{h-1})/h$.
For a real sequence $v$ extended by zero to negative integers write
\[
 B_hv(n)=\frac1h\sum_{j=0}^{h-1}v(n-j),\qquad
 \calE_T(v)=\sum_{0\le n\le T}\ \sum_{\substack{h=2^k\le T\\ k\ge0}}
                 h\,|B_hv(n)|^2 .
\]
For every fixed $C>0$, Parseval and \eqref{eq:norm} give
\begin{equation}\label{eq:windows}
 \calE_{\lfloor CX\rfloor}(e)\ll_C\int |V|^2/|w|\ll_C Q(X).
\end{equation}
Indeed, for $x=h|w|$ one has
\[
 h|w|\,|U_h|^2\le\min(x,4/x)
 \le P(2x)-P(x),\qquad P(x)=12x/(2+x).
\]
Sum over dyadic $h$ and use $r^{2n}\ge e^{-C}$ up to $CX$.
Here and below $e$ as a sequence denotes $(e_n)$ of \eqref{eq:exact}.

\begin{lemma}[Finite gap estimate]\label{le:finite}
If a real sequence $(p_n)$ satisfies
$1/(2\sqrt n)\le p_n-p_{n-1}\le3/4$ for $n\ge1$, then for each
integer $T\ge0$,
\[
 \sum_{a_{i+1}\le T}\frac{g_i^4}{a_{i+1}}
 \le 16384\,\calE_T(N-p).
\]
\end{lemma}

\begin{proof}
Fix $a=a_i<b=a_{i+1}\le T$, $g=b-a$, and put $v=N-p$.
For $2\le g<8$ take $h=1$. For $g\ge8$ choose dyadic $h$
with $8h\le g<16h$. For $0\le t<h$ pair the windows ending at
\[
 x_t=a+h-1+t,\qquad y_t=b-h+t.
\]
Both windows lie in $[a,b)$ and matched entries differ in position
by at least $g/2$. Since $N$ is constant there,
$B_hv(x_t)-B_hv(y_t)\ge g/(4\sqrt b)$. Thus
\[
 g^2/b\le32\bigl(|B_hv(x_t)|^2+|B_hv(y_t)|^2\bigr).
\]
For $g=1$ the same squared inequality holds with $h=1,x_0=a,y_0=b$,
since the jump of $v$ is at least $1/4$. Sum over $t$, multiply by
$h$ and use $g^2\le256h^2$. The cost for $g^4/b$ is at most $8192$
times the two sums of weighted squares. Within each family all
endpoints are distinct, lying respectively in $[a,b)$ and $(a,b]$.
This proves the lemma, including adjacent unit gaps.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:inverse}]
Apply Lemma~\ref{le:finite} with $p_n=m_n$ and
$T=\lfloor2X\rfloor$. It remains to prove the cubic estimate.
We prove it through $3X$ for later use.
If $J=N(3X)>6\sqrt X$, then on $[6X,7X]$ we have
$D(n)\ge J(J+1)/2-1-n\gg J^2$. Thus
$Q(X)\gg XJ^4\gg X^{3/2}J^3$, which suffices.

Otherwise, for each $n\le3X$ choose the largest dyadic $h$ at most
$\max(1,\sqrt{n+1}|e_n|/16)$. For $e_n\ge0$ take the length-$h$
window starting at $n$, and for $e_n<0$ the one ending at $n$.
In the latter case $|e_n|\le m_n\le3\sqrt{n+1}$, so for $h>1$
we have $h<(n+1)/2$. In either case \eqref{eq:increments} and
monotonicity of $N$ give a constant sign and magnitude at least
$|e_n|/2$ throughout the window. Its endpoint $j$ is at most $4X$,
and $\sqrt{n+1}|e_n|^3\ll h|B_he(j)|^2$.
Each $(h,j)$ is used at most twice. Sum and use \eqref{eq:windows}.
Finally the difference in \eqref{eq:exact} adds only $O(\log(2X))$
to the bounds for the second and weighted third powers, up to
constant factors, and $Q(X)\gg X^{3/2}$.

To cover the remaining bounded range of $X$, enlarge the constant. If $D$ vanished at
$1,\ldots,5$, the only positive
terms through $5$ would be $1,3,5$. Both $(1,5)$ and $(3,3)$
then arrive at $6$. Thus $Q(X)\ge e^{-6}$ for $X\ge1$. On bounded ranges of $X$
the left side of \eqref{eq:inv} is uniformly bounded by $N(n)\le n+1$.
\end{proof}

\ssec{Fourth powers on disjoint intervals}
To prove \eqref{eq:var} put $\rho(t)=N(t)-\alpha\sqrt t$ and
$\Phi(u)=u|u|^3$. By the cubic estimate just proved,
\[
 \int_0^{3X}\sqrt t\,|\rho(t)|^3\dd t\ll Q(X).
\]
On each unit interval use the left endpoint, with a bounded
error in $\rho$ absorbed by $Q(X)\gg X^{3/2}$. The function
$\Phi(\rho)$ jumps upwards and between jumps has derivative
$-2\alpha |\rho(t)|^3/\sqrt t$. Thus its weighted total variation is
\begin{equation}\label{eq:variation}
 \int_{(0,2X]} t\,|\mathrm d\Phi(\rho(t))|
 =2X\Phi(\rho(2X))-\int_0^{2X}\Phi(\rho(t))\dd t
       +4\alpha\int_0^{2X}\sqrt t\,|\rho(t)|^3\dd t.
\end{equation}
Indeed, double the continuous decrease and add the signed change
with weight $t$, integrating by parts. The negative part of $\rho(t)$
is at most $\alpha\sqrt t$. If $N(2X)>4\sqrt X$, counting pairs
on $[4X,5X]$ gives $Q(X)\gg XN(2X)^4$. Otherwise any positive
value $w=\rho(2X)$ persists at height at least $w/2$ on the next
$w\sqrt X/4$ units within $[2X,3X]$. In either case the right
side of \eqref{eq:variation} is $O(Q(X))$.

Now use $|u-v|^4\le8|\Phi(u)-\Phi(v)|$ and disjointness.
Taking the right half of each open gap and approaching its right
endpoint from below recovers the gap estimate in \eqref{eq:inv}.
Also the jump at $a_i>0$ has size
$\gg(1+|i-\alpha\sqrt{a_i}|)^3$, so
\[
 \sum_{0<a_i\le2X} a_i(1+|i-\alpha\sqrt{a_i}|)^3\ll Q(X).
\]

\ssec{A bound for the terms following long gaps}
Let $m$ denote the number on the left of \eqref{eq:tail}. If
$0\le U\le X/2$, merge the intervals $[a_{i+1},a_{i+1}+U]$
for those gaps and intersect with $[X,2X]$. There are at most
$m$ disjoint intervals of total length at most $mU$. We may
use \eqref{eq:var} on closed intervals by taking left limits.
By H\"older and \eqref{eq:tail},
\begin{equation}\label{eq:bands}
 \mathcal P(X,H,U)\ll
 \frac{mU}{\sqrt X}+m^{3/4}\left(\frac{Q(X)}X\right)^{1/4}
 \ll Q(X)\sqrt X\,\frac{H+U}{H^4}.
\end{equation}
Under Corollary~\ref{co:follow} we also have $m\ll W$ and
$\mathcal P\le\min\{N(2X),m(1+U)\}$. If $W=X/H$ or $U>X/2$,
then $W(H+U)/\sqrt X\gg\sqrt X$. Otherwise \eqref{eq:bands}
gives the third bound in \eqref{eq:follow} directly.

For instance, $D(n)=O_\eps(n^{1/4+\eps})$ for every $\eps>0$
would give at most $X^{3/14+o(1)}$ completed gaps longer than
$X^{4/7}$, and only $o(\sqrt X)$ terms within $X^{11/14-\eta}$
after them for any fixed $\eta>0$. This implication is conditional
for Rosen's sequence.

\ssec{Other pair conventions}
There is a direct normalization of Theorem~\ref{th:inverse}.
Let $T(n)$ count all labelled pairs, including the origin, and set
\[
 D_{\lambda,\sigma}(n)=
 \tfrac12\bigl(T(n)+\sigma N(n/2)\bigr)-\lambda(n+1),
 \qquad \lambda>0,\quad \sigma\in\{-1,0,1\}.
\]
These are the strict, half-labelled and weak counts, respectively.
Our $D$ is $D_{1,1}$. In \eqref{eq:inv} replace $D$ by
$D_{\lambda,\sigma}$ in $Q$ and $v$ by
$N(n)-\alpha\sqrt{\lambda n}+\sigma d$.
Indeed take $F_*=\sqrt{2\lambda/w}-\sigma d$ and
$A=(F+\sigma d)\sqrt{w/(2\lambda)}$. Since $F(r^2)\ge1$, the sign
condition holds. In \eqref{eq:key} the right side becomes
\[
 \lambda^{-1}
 \left(g_{\lambda,\sigma}+\sigma dV-\tfrac\sigma2(1+z)V(z^2)
       -\frac{F_*^2+\sigma F_*(z^2)-2\lambda/w}{2w}\right),
\]
where $V$ uses the new model and $g_{\lambda,\sigma}$ the new error.
The residual has the same integral bound up to constants. The model
increments are multiplied by $\sqrt\lambda$. For integrality use
a shift $\lfloor c_\lambda\sqrt X\rfloor$ on $[X,2X]$ with
$c_\lambda>0$ small. The increment is bounded away from zero and
at most $1/2$. In the gap proof only finitely many initial unit
gaps can violate the upper increment condition and their cost is
bounded. The cubic proof changes only by fixed factors, using
$J>C_\lambda\sqrt X$ for its first case and reducing the window
length by a fixed factor if necessary. For bounded $X$ the first
seven errors cannot all vanish. Equality at zero would force
$\lambda=(1+\sigma)/2$. The strict case is then excluded, the
half-labelled case fails at one by parity, and the weak case was
handled above. Only finitely many prefixes through six are possible,
so compactness gives uniformity here too. All constants are uniform
on compact subintervals of $0<\lambda<\infty$.
We use only $D_{1,1}$ in the constructions.

\section{Individual scales and oscillation}\label{sec:individual}

The identity \eqref{eq:key} separates a linear term amenable to
coefficient estimates from a quadratic term controlled on the circle.
For integers $1\le m\le X$, extend $D$ by zero to negative integers and put
\[
 \Omega_X(m)=\frac1m\sum_{k=1}^m\sum_{n\ge0}e^{-n/X}
                         |D(n)-D(n-k)|^2 .
\]
Let $\M_X D(j)$ be the supremum of centered interval averages on
$\mathbb Z$ of $|D|\1_{[0,3X]}$ at $j$.

\begin{lemma}\label{le:coef}
Uniformly for $0\le j\le3X$ and large $X$,
\begin{equation}\label{eq:coef}
 |[z^j]U_m^4 V|
 \ll \frac{\min\{\M_X D(j),(X/m)^{1/p} M_p(3X)\}}{\sqrt m}
   +\frac{\Omega_X(m)+Q(X)^{2/3}}{m^{5/2}}
   +\frac{Q(X)^{1/3}}m .
\end{equation}
Here $2\le p\le\infty$ and $\Omega_X(m)\le4Q(X)$.
\end{lemma}

\begin{proof}
Multiplying \eqref{eq:key} by $2\sqrt w$ gives
\begin{equation}\label{eq:expansion}
 2\sqrt2\,V=2\sqrt w\,g-w^{3/2}V^2+
 \sqrt w\,\{2dV-(1+z)V(z^2)-R_0/w\}.
\end{equation}
The coefficients of $U_m^4\sqrt w$ are $O((m+n)^{-3/2})$ at
index $n$. For $n\le8m$ use
$U_m^2\sqrt w=(1-z^m)^2/(m^2 w^{3/2})$ and average twice more.
For $n>8m$ average the coefficients of $\sqrt w$, which are
$O(n^{-3/2})$. The kernel thus has $\ell^{p/(p-1)}$ norm
$O(m^{-1/2-1/p})$. Alternatively, summing its convolution on
$[0,m)$ and $[2^km,2^{k+1}m)$ gives $O(m^{-1/2}\M_X D(j))$.
This proves the bound for the linear term.

For the other terms use the circle integral with $r^{-j}\le e^{3/2}$.
The braces have $L^2$ norm $O(Q(X)^{1/3})$ by Proposition~\ref{pr:norm}.
Cauchy--Schwarz applies since
$\int |U_m|^8|w|\le(2/m)\int |U_m|^2\le 2/m^2$.
For the quadratic term let $q=1-1/m\le r$ and
$\omega=\min(1,m|w|)$. Since $|1-qz|\ge1/m$ and $\big||1-qz|-|w|\big|\le1/m$,
we have $|w/(1-qz)|\asymp\omega$ and
$(m|w|)^{5/2}|U_m|^4\ll\omega^2$. Lemma~\ref{le:poles} with this
$q$ gives
\[
 m^{5/2}\int |U_m|^4|w|^{3/2}|V|^2
 \ll \int \omega^2\frac{|V|^2}{|w|}
 \ll \int \omega^2|E/w^2|^2
 \ll \int\omega^2 |g|^2 + Q(X)^{2/3}.
\]
Put $S=\sum_{k=1}^m|1-z^k|$. Pairing $k$ with $m-k$ gives
$m|1-z^m|\le2S$. In the identity
\[
 mw=w\sum_{k=1}^m(1-z^k)+z(1-z^m)
\]
divide by $1-qz$. Since $|w/(1-qz)|\le2$, we get
$m|w/(1-qz)|\le4S$. Thus $\omega^2\ll m^{-1}\sum_{k=1}^m|1-z^k|^2$
by Cauchy--Schwarz. Parseval proves the estimate and also gives
$\Omega_X(m)\le4Q(X)$.
\end{proof}

\ssec{Proof of the upper bounds}
Under Theorem~\ref{th:power} put $Y=\Lambda(X)$. Then
$Q(X)\ll XY^2$ by H\"older and exponential summation.
Take $m=\lceil K_p(X)\rceil$. The right side of \eqref{eq:coef} is
\begin{equation}\label{eq:three}
 \ll Y X^{1/p}m^{-1/2-1/p}
  +XY^2m^{-5/2}+(XY^2)^{1/3}m^{-1}
 \ll m/\sqrt X .
\end{equation}
The first two comparisons require respectively
$(m/X)^{3/2+1/p}\ge Y/X$ and $(m/X)^{7/4}\ge Y/X$.
The last term is $o(m/\sqrt X)$ even for $m\asymp K_4(X)$.
As $m=o(X)$, for $X\le j\le2X$ the averages of $N$ ending at
$j$ and $j+4(m-1)$ bracket $N(j)$. On these windows the model
varies by $O(m/\sqrt X)$. This proves the claimed bound on $N$,
also at real arguments by taking integer parts.

Since $N(x)\sim\alpha\sqrt x$, consecutive terms $a<b$ have
$b/a\to1$. Use $N(b-)=N(a)$ and $K_p(t)\asymp K_p(a)$ for
$a\le t\le b$ to get the gap bound. Conversely a gap forces
an absolute discrepancy at least $\alpha(\sqrt b-\sqrt a)/2$
at its start or as we approach its end. For the smooth scale
$H$, since $H(t)/H(a)\to1$ uniformly on such intervals,
\begin{equation}\label{eq:ratio}
 G\le4\Delta/\alpha .
\end{equation}

Under Theorem~\ref{th:log} put $Y=L(X)$ and
$m=\lceil\kappa H(X)\rceil$ for fixed $\kappa>0$.
We have $Q(X)\le(C M^2+o(1))XY^2$ by exponential summation. Since
$H(X)^{7/2}=X^{3/2}Y^2$, the linear term for $p=\infty$ and the
last term of \eqref{eq:coef} are $o_\kappa(V_0(X))$.
Bracketing as before gives
$\Delta\ll\kappa+\kappa^{-5/2}M^2$ with absolute constants.
Take $\kappa=M^{4/7}$, or let $\kappa\downarrow0$ if $M=0$.

\ssec{When can the bound be strict in order?}
More generally assume $p>4$, $M_p\ll\Lambda$ and $Y=\Lambda(X)$.
For $m=\lceil\kappa K_4(X)\rceil$, the first and last terms of
\eqref{eq:three} are $o_\kappa(K_4(X)/\sqrt X)$ since $Y=o(X)$.
If for each fixed $\kappa>0$
\begin{equation}\label{eq:little}
 \Omega_X(\lceil\kappa K_4(X)\rceil)=o(XY^2),
\end{equation}
the quadratic term of \eqref{eq:coef} is of this smaller order too.
Bracketing and letting $\kappa\downarrow0$ gives little-oh in both
bounds of Theorem~\ref{th:power}. Conversely a gap of length
$\ge\xi K_4(X)$ inside $[X,2X]$ forces
$\Omega_X(\lceil\xi K_4(X)/32\rceil)\gg_\xi XY^2$ for large $X$,
by comparing two separated windows inside the gap.

Convergence of $D(n)/\Lambda(n)$ suffices for \eqref{eq:little}.
The remainder after subtracting the limiting multiple of $\Lambda(n)$
has weighted squared norm $o(XY^2)$, also after a backward shift.
Let $u_n$ equal $\Lambda(n)$ on a monotone tail and zero earlier.
Since $(u_n-u_{n-k})^2\le u_n^2-u_{n-k}^2$, we obtain
\[
 \sum_{n\ge0}e^{-n/X}(u_n-u_{n-k})^2
 \le (1-e^{-k/X})\sum_{n\ge0}e^{-n/X}u_n^2
 \ll (k/X)XY^2.
\]
Use doubling for the last sum and $k\le m=o(X)$. This proves
in particular the last upper assertion of Theorem~\ref{th:log}.

\ssec{A refinement for finite means}
For $p<\infty$ in Theorem~\ref{th:power} put $s=1+3p/2$.
For $C$ sufficiently large in terms of the hypothesis, $p$ and
$\Lambda$,
\begin{equation}\label{eq:excess}
 \sum_{\substack{X\le a_i<a_{i+1}\le2X\\g_i\ge C K_4(X)}}
     g_i^s\ll X^{1+p/2}\Lambda(X)^p.
\end{equation}
Indeed, for a gap of length $g$ in this sum let $m=\lfloor g/32\rfloor$.
There are $\gg g$ disjoint pairs of endpoints of averages $U_m^4$
lying wholly inside the gap and separated by at least $g/2$.
Use endpoints in the first and last quarters, allowing for the
$4(m-1)$ preceding positions. By \eqref{eq:increments}, at least
one coefficient per pair has magnitude $\gg g/\sqrt X$. The last
two terms in \eqref{eq:coef} together account for at most half of
this by the choice of $C$. Thus $\M_X D(j)\gg g^{3/2}/\sqrt X$
at $\gg g$ distinct indices. The gaps are disjoint.

For completeness $\sum_j(\M_X D(j))^p\ll_p\sum_{n\le3X}|D(n)|^p$.
Indeed, for averages exceeding $t>0$ discard values at most $t/2$.
Choose disjoint witnessing intervals in decreasing order of length.
Their triples cover all the centers, so the number of such centers
is at most $(6/t)\sum_{|D(n)|>t/2,\ n\le3X}|D(n)|$.
Integrate against $pt^{p-1}\dd t$. This proves \eqref{eq:excess}.
The estimate is useful above the quadratic threshold when $2<p<4$.

\section{Prescribing many gaps}\label{sec:packets}

We first prove a finite-mean version of the construction. A group
of mass $m$ near $X$ occupies length comparable to $m\sqrt X$.
Opening a gap on this scale costs about $m\sqrt{m\sqrt X}$ in the
linear part of the pair error, near that gap. Its $p$th power
summed over this length explains the exponent below.

\begin{proposition}\label{pr:profile}
For $2\le p<\infty$ the conclusion of Theorem~\ref{th:profile} holds
with $M_p(Y)\ll\Lambda(Y)$ if its second constraint is replaced by
\begin{equation}\label{eq:p-profile}
 \sum H^{1+3p/2}\le C X^{1+p/2}\Lambda(X)^p.
\end{equation}
\end{proposition}

\ssec{Continuous counts}
For a locally finite positive measure $\mu$ on $[0,\infty)$ put
$A_\mu(t)=\mu[0,t]$, extended by zero to $t<0$, and
\[
 P_\mu(t)=\tfrac12(\mu*\mu)([0,t])+\tfrac12 A_\mu(t/2)-1
 \qquad(t\ge0).
\]
For unit atoms including zero this counts the required pairs.
Use the density and primitive
\[
 b(t)=ct^{-1/2}\1_{t>0},\quad c=\sqrt{2/\pi},\quad
 B(t)=2c\sqrt{t_+}=\alpha\sqrt{t_+},\qquad \sigma(\dd t)=b(t)\dd t ,
\]
where $b=0$ on $t\le0$. The beta integral gives
$b*b=2\1_{t>0}$. Choose $T$ large with $K=B(T)-d$ integral.
Take $K$ atoms at $0,1,3,\ldots,2K-3$ and the density $b$ after $T$.
The resulting $\mu_0$ differs from $\sigma$ by a compactly supported
signed measure $\lambda$ of mass $-d$. Then
\begin{equation}\label{eq:base}
 P_{\mu_0}(t)=t+O(1).
\end{equation}
Indeed, $(\sigma*\lambda)([0,t])=-d B(t)+O(t^{-1/2})$ for large $t$,
and $-d B(t)+B(t/2)/2=0$.

We use the following elementary concentration estimate. If a function
$S$ of finitely many independent variables changes by at most $c_i$
upon varying coordinate $i$ alone, then
\begin{equation}\label{eq:bd}
 \Prob(|S-\E S|>s)\le 2\exp(-2s^2/\textstyle\sum c_i^2)
\end{equation}
when the denominator is positive. Reveal coordinates in order.
Each difference of conditional expectations has conditional mean
zero and range of length at most $c_i$. Its conditional log moment
generating function has second derivative at most $c_i^2/4$, being
a variance under exponential tilting. Integrate twice, iterate and
optimize the exponential Markov bound for either sign.

\ssec{Packets of equal total mass}
Use the quantile variable $v=B(t)-d$, so $t=y(v)=(v+d)^2/\alpha^2$.
For real $X$ large let $q_X$ be the smallest multiple of eight
at least $B(X)-d$. Start at a fixed large dyadic $X_0$ with
$T=y(q_{X_0})$. For dyadic $X\ge X_0$ the quantile intervals
$[q_X,q_{2X}]$ have length $\asymp\sqrt X$ and physical endpoints
$X+O(\sqrt X)$ and $2X+O(\sqrt X)$. For every request $H$ take a
packet of length $8m$ in the quantile variable,
$m=\lceil H/\sqrt X\rceil$. Lay these packets consecutively from
the left. They fit in the first half for small enough $\eps_0$.
Fill the remainder with packets having $m=1$. Including this padding
and writing $s=1+3p/2$, we have at scale $X$
\begin{equation}\label{eq:costs}
 \sum_i m_i\ll\sqrt X,\quad
 \sum_i m_i^s\ll \sqrt X\big(\Lambda(X)/X^{1/4}\big)^p,\quad
 \sum_i m_i^4\ll \Lambda(X)^2.
\end{equation}
The second estimate absorbs the padding since $\Lambda(X)\gg X^{1/4}$.
The last follows from the first two by H\"older with weights
$1-2/p,2/p$.

Divide a packet into eight equal parts and choose with probability
one half either parts $1,4,5,8$ or parts $2,3,6,7$.
In each occupied part of the first half put $2m$ coincident
points at a uniform interior location. Reflect the result about
the packet midpoint to fill the second half. Count the copies by
index until we separate them below. Use independent choices between
packets. The expected measure is Lebesgue measure in the quantile
coordinate, since a part is occupied with probability $1/2$.
Total mass and first moment there are deterministic and agree
with Lebesgue measure by reflection.

Either choice leaves two consecutive interior parts empty between
occupied parts. Even after separating the copies within their
respective parts, the resulting gap exceeds $H$ since
$y'(v)\ge\sqrt X/c$ and the empty length is at least $2m$.
It is $O(H)$, and for requested packets both endpoints are in
$[X,2X]$ by the room left on the right.

Let $\tau_i$ be the signed change from $\mu_0$ on the physical
interval $I_i$ of a packet, $W_i(t)=\tau_i[0,t]$ and $h_i=|I_i|$.
These primitives vanish off $I_i$, and
\begin{equation}\label{eq:packet}
 h_i\asymp m_i\sqrt X,\qquad
 \|\tau_i\|_{\TV}+\|W_i\|_\infty\ll m_i,\qquad
 \left|\int W_i(t)\dd t\right|\ll m_i^3.
\end{equation}
For the last assertion integrate by parts. The constant and linear
terms of the quadratic $y$ at the packet midpoint cancel exactly.

\ssec{The linear interaction}
Write $\tau^{(X)}=\sum_{i\text{ at }X}\tau_i$, $W^{(X)}=\sum_{i\text{ at }X}W_i$,
and use $\tau,W$ for the sums over all packets.
Changing $\mu_0$ to $\mu_0+\tau$ changes its pair count by
\begin{equation}\label{eq:measure}
 b*W+\lambda*W+\tfrac12\tau*W+\tfrac12 W(t/2).
\end{equation}
All convolutions are locally finite. The second and last terms are
$O(\sqrt{\Lambda(t)})$ for large $t$ by disjoint interiors and \eqref{eq:costs}.

For $0\le t\le5X$ set $A_i=m_i\sqrt{h_i}$. We claim
\begin{equation}\label{eq:decay}
 |b*W_i(t)|\ll F_i(t):=
 A_i(1+\dist(t,I_i)/h_i)^{-3/2}.
\end{equation}
At distance at most $h_i$ integrate $b$ over length $h_i$. Farther
to the right, at distance $v>h_i$, subtract a constant from the
kernel and use \eqref{eq:packet}. This gives
$O(m_i^3 v^{-1/2}+m_i h_i^2 v^{-3/2})$, which suffices since
$v\le5X$. For $t>5X$ the same bound is $O(m_i^3/\sqrt t)$.
As $\sum_i m_i^3\le(\sum_i m_i^2\sum_i m_i^4)^{1/2}\ll \sqrt X\Lambda(X)$,
the latter bounds sum to $O(\Lambda(t))$ over $X<t/5$.

Order the packets at $X$ by increasing $m_i$. At fixed $t$, those
with $m_i\in[M,2M)$ have total $F_i(t)$ of order at most
$X^{1/4}M^{3/2}$ by disjointness and the summable decay in
\eqref{eq:decay}. Summing dyadically downwards gives
$\sum_{j\le i}F_j(t)\ll A_i$. Telescoping the $p$th power and using
$\sum_{n\ge0}F_i(n)\ll A_i h_i$, we get
\begin{equation}\label{eq:linear}
 \sum_{n\le5X}|b*W^{(X)}(n)|^p
 \ll_p \sum_i A_i^{p-1}\sum_{n\ge0}F_i(n)
 \ll_p X^{1/2+p/4}\sum_i m_i^s\ll X\Lambda(X)^p.
\end{equation}

\ssec{The quadratic interaction}
Fix all choices on earlier scales and write $W_{<X}$ for their
total primitive. The new quadratic contribution is
\[
 U_X=\tau^{(X)} * W_{<X}+\tfrac12\tau^{(X)} * W^{(X)} .
\]
This follows from $\tau_i*W_j=\tau_j*W_i$.
It is supported in $[X,6X]$. At each $t$ all mixed products have
conditional expectation zero, by independence and centering.
A self-product can contribute only when $t/2\in I_i$, hence
$|\E U_X(t)|\ll\max_i m_i^2\ll\Lambda(X)$.

For a current packet $i$ let $M_i$ be the maximum of $m_i$ and
the sizes $m_j$ of all current or earlier packets with
$I_j\cap(t-I_i)\ne\varnothing$. Changing packet $i$ costs
$O(m_iM_i)$ in $U_X(t)$. Indeed pair its change in measure against
the sum of the other primitives, bounded by $O(M_i)$ on $t-I_i$,
and bound its self-product separately by $O(m_i^2)$.
We have
\begin{equation}\label{eq:assign}
 \sum_{i\text{ at }X} m_i^2 M_i^2\ll \Lambda(X)^2.
\end{equation}
For $M_i=m_i$ use \eqref{eq:costs}. Otherwise assign $i$ to a
maximizing $j$. All $I_i$ assigned to $j$ meet $t-I_j$, each
has length $O(m_j\sqrt X)$ and $|I_j|\ll m_j\sqrt X$ even for an
earlier $j$. Their disjoint interiors give $\sum_{i\to j}m_i\ll m_j$.
Thus the cost in \eqref{eq:assign} is $O(m_j^4)$ per $j$.
Sum \eqref{eq:costs} over all scales up to $X$, using
$\Lambda(Y)\le (Y/X)^{1/4}\Lambda(X)$ on earlier scales $Y$.

By \eqref{eq:bd}, $\E|U_X(n)|^p\ll_p \Lambda(X)^p$.
Choose a realization at this scale with all points interior and
$\sum_{n\le6X}|U_X(n)|^p\ll X\Lambda(X)^p$, then proceed to the
next scale. This conditional choice controls every mixed product
when its later scale is fixed. Each $n$ belongs to only boundedly
many $[X,6X]$. Combining \eqref{eq:base}, \eqref{eq:measure},
\eqref{eq:linear} and the tail bound proves
\[
 \sum_{n\le Y}|P_{\mu_0+\tau}(n)-n|^p\ll Y\Lambda(Y)^p.
\]

\ssec{Rounding and consequences}
Replace each group of $2m$ coincident points by $2m$ consecutive
odd integers in the interior of its part, each within $4m+2$ of
the original position. This is possible since the physical length
of the part is $\gg m\sqrt X$. No points collide and empty parts
remain empty. This gives the asserted runs on either side of the
chosen gaps.

Write $S$ for the count before separation and put $S(t)=0$ for
$t<0$. For a cutoff $Y$ only packets with $X\le Y$ can contribute
through $Y$ in either count. By \eqref{eq:costs} we can choose a
common integer $k\ll \sqrt{\Lambda(Y)}$ at least twice the maximum move
on those scales. Then $S(n-k)\le R(n)\le S(n+k)$ for $0\le n\le Y$.
The bound for $S$ through $Y+k$, with an additional $O(Y k^p)$
for shifting the main term, proves Proposition~\ref{pr:profile}.

Taking $p=2$ proves Theorem~\ref{th:profile}.
For $2\le p\le4$ a single request $H=K_p(X)$ on each scale
satisfies \eqref{eq:p-profile} with equality for $C=1$.
This proves sharpness in Theorem~\ref{th:power} in this range,
since the discrepancy at one end has order at least $H/\sqrt X$. For $2<p<4$ the
same proposition matches \eqref{eq:excess} for lists wholly above
its threshold, up to constants in the constraints.

Both discrepancy moments in \eqref{eq:inv} can also reach the order
of $Q$. At $p=2$ use a small constant times $X/H$ copies of
$H=\max\{\sqrt X,(X\Lambda(X)^2)^{1/3}\}$ on each scale.
Then $H^3\asymp X\Lambda(X)^2$ and
\eqref{eq:profile} holds. On a fixed fraction of each gap,
$|v|\gg H/\sqrt X$ by constancy of $N$. The second power sums to
$\gg H^2$ and the weighted third power to $\gg H^3$ on $[X,2X]$.
This also gives the correct order for the fourth moment of the gaps.

\begin{proof}[Proof of Corollary~\ref{co:simultaneous}]
Write $A_X$ for the infimum in the statement. By Theorem~\ref{th:inverse}
and $Q(X)\ll X^{3/2}$,
\[
 \frac{A_X\log X}{8}
 \le\int_1^{X^{1/8}}u^3T_X(u)\dd u
 \le\frac{1}{4X^2}\sum_{X\le a_i<a_{i+1}\le 2X}g_i^4
 \ll\sqrt X .
\]

For the converse take $Z=2^{k/2}$ for every large integer $k$.
For $0\le j\le J=\lceil k/16\rceil$ request
\[
 r_j=\left\lceil\frac{\sqrt Z}{2^{4j}\log Z}\right\rceil
 \quad\text{gaps longer than}\quad H_j=2^j\sqrt Z .
\]
Since $Z^{1/8}\le 2^J<2Z^{1/8}$, summing the requests and the
rounding errors separately gives
\[
 \sum_j r_jH_j\ll Z/\log Z+Z^{5/8}=o(Z),\qquad
 \sum_j r_jH_j^4\ll (J+1)Z^{5/2}/\log Z+Z^2 2^{4J}\ll Z^{5/2}.
\]
To cover all real $X$, on each dyadic scale $Y$ combine the lists
for $Z=Y$ and $Z=\sqrt2\,Y$. Together they satisfy \eqref{eq:profile}
with $\Lambda(Y)=Y^{1/4}$. In the proof of Theorem~\ref{th:profile}
the estimates are uniform in the order of the packets.
Start each list at $q_Z$. It occupies
$8\sum_j r_j\lceil H_j/\sqrt Y\rceil=o(\sqrt Y)$ quantile units,
whereas $q_{\sqrt2\,Z}-q_Z\asymp\sqrt Y$. Fill the remaining space
with packets of size one. Since $Z\le y(q_Z)=Z+O(\sqrt Z)$ and
$y'\asymp\sqrt Y$ throughout the block, each requested list lies
in $[Z,\sqrt2\,Z]$ in physical coordinates.

For any large real $X$ take the least such $Z\ge X$. Then
$[Z,\sqrt2\,Z]\subset[X,2X]$. For $1\le u\le X^{1/8}$ take the least
$j$ with $2^j\ge u$. We have $j\le J$, $H_j\ge u\sqrt X$ and
$T_X(u)\ge r_j\gg\sqrt X/(u^4\log X)$ since $2^j<2u$.
\end{proof}

\begin{proof}[Attainment in Corollary~\ref{co:follow}]
Take $r=\lceil\eps W\rceil$ identical requests of length $H$ on each
scale, with $\eps>0$ small. From the left of the quantile interval
use $r$ consecutive blocks of length
$8\lfloor(q_{2X}-q_X)/(16r)\rfloor$. They lie in the first half.
Each has length $\asymp\sqrt X/r$, at least $16m$ since
$r m\ll\eps\sqrt X+H/\sqrt X$ and $H=o(X)$.
Put one requested packet at the start of each block. Fill all
remaining space with packets of size one.

The right run gives $\gg\min(1+U,H/\sqrt X)$ terms per block.
This suffices for $U\le C H$ with any fixed $C$. For $U>CH$ and
$C$ sufficiently large, the interval after the gap reaches the
padding of its block within distance $U/2$. This padding has length
$\gg X/r$ in physical coordinates. Each whole padding packet has
eight terms and length $O(\sqrt X)$, so we obtain
$\gg\min(U,X/r)/\sqrt X$ terms per block, increasing $C$ if needed.
Here the full padding consists of whole packets, and if it is only
partially covered we can lose at most the last one. Different blocks
contribute distinct terms. Since $r\asymp W$ this proves the claim.
\end{proof}

\section{Compensating for a single long gap}\label{sec:pulses}

The packet construction pays for the linear effect of each gap.
To attain the second exponent in \eqref{eq:theta} we must cancel
that effect. Work in coordinates with time divided by $X$ and
mass by $\sqrt X$. The density $b$ is unchanged. Removing a relative
interval of length $h$ near $1$ changes the cumulative convolution
by order $h^{3/2}$ at its edge. We will reduce this to $O(h^{7/4})$
by modifying the density in two earlier intervals whose sums lie
near $1$. Write $\I f(t)=\int_{-\infty}^t f(v)\dd v$.

\begin{lemma}\label{le:block}
Let $h>0$ be sufficiently small, $\delta=h^{1/4}$, and
$1\le\tau\le1+h$. Let $f_*$ be continuous on $[1/10,11/10]$,
with $|f_*-b|\le h$ there. There exists a signed density $p_0$
supported in this interval such that $\int p_0=0$,
$f_*+p_0\ge0$ there, and
\begin{align}
 \|p_0\|_1&\ll h^{1/4},\qquad \|p_0\|_\infty\ll1,\qquad
 \|\I p_0\|_\infty\ll h, \label{eq:p0}\\
 \|B*p_0+\tfrac12\I(p_0*p_0)\|_\infty&\ll h^{7/4}. \label{eq:cancel}
\end{align}
The density $f_*+p_0$ vanishes on $[\tau+(13+\delta)h,\tau+14h]$
and is positive elsewhere on the block up to endpoints. Outside this gap and eighteen
ramps of length $\delta h$ it is
$\gamma b(1+O(h^{1/8}))$ on a bounded number of pieces,
$\gamma\in\{3/4,1,3/2\}$. All constants are absolute.
\end{lemma}

\begin{proof}
For $\Delta_a f(t)=f(t)-2f(t-a)+f(t-2a)$ put
\[
 \psi=\Delta_3\1_{[0,1]},\qquad
 \chi=\Delta_{10}(\delta^{-1}\1_{[0,\delta]}),\qquad
 \phi=b*\chi,\qquad J=\tfrac14\psi*\chi .
\]
Then $J$ is the sum of nine disjoint translates of a unit trapezoid
with the indicated signed heights. The unit trapezoid rises linearly
over $[0,\delta]$, stays at one until $1$ and falls linearly until
$1+\delta$. Its area is one.
\[
\begin{array}{c|rrrrrrrrr}
 \text{start}&0&3&6&10&13&16&20&23&26\\ \hline
 \text{height}&1/4&-1/2&1/4&-1/2&1&-1/2&1/4&-1/2&1/4\\
 \text{cumulative area}&1/4&-1/4&0&-1/2&1/2&0&1/4&-1/4&0
\end{array}
\]
In particular $\I J$ has extrema $\pm1/2$. We want the final
density near $1$ to be $f_*(1-J_h)$, where $J_h(t)=J((t-\tau)/h)$.

Both differences have zero integral and first moment and $L^1$
norm at most four. Integration over intervals of length $\delta$
gives $\|\phi\|_\infty\ll\delta^{-1/2}$ and integration in the
opposite order gives bounded $L^1$ norm on $[0,100]$.
Taylor's formula gives $\phi(t)=O(t^{-5/2})$ for $t>100$.
Also $\I\phi=B*\chi=O((1+t)^{-3/2})$ for $t\ge0$, so $\int\phi=0$.
Each kernel in the list
\begin{equation}\label{eq:kernels}
 \I\psi,\quad\I\phi,\quad B*\psi,\quad B*\phi,\quad
 \I(\psi*\psi),\quad\I(\psi*\phi),\quad\I(\phi*\phi)
\end{equation}
vanishes on the negative axis and is $O((1+t)^{-3/2})$ on the
positive axis, uniformly in $\delta$. For $B*\psi$ use Taylor's
formula. For $B*\phi=2t_+*\chi$ use affine cancellation beyond the
support of $\chi$. The last three kernels are respectively bounded
with compact support, $(B*\psi)*\chi$, and $2t_+*\chi*\chi$,
by $b*b=2\1_{t>0}$. These identities follow by Fubini on bounded
intervals. Thus each kernel has a bounded sum of absolute values
over arbitrary integer translates at a point. For $\phi$ itself
this bound is $O(\delta^{-1/2})$.

Let $m=\lfloor1/(20h)\rfloor$. Choose signs $\eps_1,\ldots,\eps_m$
so that, counting both orders,
\begin{equation}\label{eq:signs}
 \max_k\left|\sum_{i+j=k}\eps_i\eps_j\right|
 +\max_{k\ne0}\left|\sum_{i-j=k}\eps_i\eps_j\right|
 \ll\sqrt{m\log(2m)} .
\end{equation}
Independent fair signs suffice with positive probability. Each
sum has expectation zero or one and changes by at most four per
coordinate. Apply \eqref{eq:bd} with $s=8\sqrt{m\log(2m)}$ to
fewer than $4m$ sums. In contrast the coefficient at $i-j=0$
is exactly $m$.

With $x_i=1/5+ih$ and $\lambda_0=c/(4mh)$ set
\[
 p(t)=h^{1/4}\sum_{i=1}^m\eps_i\psi((t-x_i)/h),\qquad
 q(t)=\lambda_0 h^{1/4}\sum_{i=1}^m\eps_i\phi((t-\tau+x_i)/h).
\]
For $v=p,q$, the bounds just proved and scaling give
\[
 \|v\|_1\ll h^{1/4},\quad
 \|v\|_\infty\ll h^{1/4}\delta^{-1/2}=h^{1/8},\quad
 \|\I v\|_\infty\ll h^{5/4},\quad
 \|B*v\|_\infty\ll h^{7/4}.
\]
Consider $p^\circ=p+q-cJ_h$. In $\I(p*q)$ the pair $i,j$
contributes $\lambda_0 h^{5/2}\eps_i\eps_j$ times
$\I(\psi*\phi)$ at $(t-\tau)/h-(i-j)$. Since
$\I(\psi*\phi)=B*\psi*\chi=4B*J$, the diagonal contributes
\[
 \lambda_0 m h^{5/2}\,4(B*J)((t-\tau)/h)=c(B*J_h)(t).
\]
The two orders remove the factor $1/2$ in \eqref{eq:cancel}.
This cancels the full linear contribution of $-cJ_h$.

Group all other mixed terms by $i-j\ne0$ and the two self-products
by $i+j$. Equations \eqref{eq:kernels} and \eqref{eq:signs} bound
their total in supremum norm by
$O(h^{5/2}\sqrt{m\log(2m)})=o(h^{7/4})$.
The interactions of $J_h$ with $p+q$ cost $O(h^{9/4})$ by the
primitive bounds, and its self-product costs $O(h^2)$.
This proves \eqref{eq:p0}--\eqref{eq:cancel} for $p^\circ$.

It remains to truncate $q$ and fit the given density. The centers
of $q$ lie in $[0.75,0.81]$, so the bound for $\phi$ on the tail
gives
\[
 \int_{0.9}^\infty(1+\sqrt t)|q(t)|\dd t
 \ll m h^{1/4+5/2}
 \int_{0.9}^\infty(1+\sqrt t)(t-0.81)^{-5/2}\dd t
 \ll h^{7/4}.
\]
On the support of $J_h$, $|f_*-c|\ll h$. Take a fixed bounded
density $\omega$ of integral one supported in $[0.93,0.94]$, and put
\[
 p_0=p+q\1_{t\le0.9}-f_*J_h+\eta\omega ,
 \qquad\int p_0=0 .
\]
Then $|\eta|\ll h^{7/4}$, and $v=p_0-p^\circ$ has zero integral
and $\int(1+\sqrt t)|v(t)|\dd t\ll h^{7/4}$. Subtract
$B(t)\int v$ in $B*v$ and use $|B(t-s)-B(t)|\le2c\sqrt s$ for
$s\ge0$. This preserves \eqref{eq:cancel}, since also
$\|\I(v*u)\|_\infty\le\|v\|_1\|u\|_1$.
Now the only substantial change in density is the prescribed factor
$1-J_h$, proving the shape assertions. We record for later use
\begin{equation}\label{eq:primitive}
 \I p_0(t)=-ch\,(\I J)((t-\tau)/h)+O(h^{5/4}).
\end{equation}
\end{proof}

\section{An infinite construction and its discretization}\label{sec:round}

We use Lemma~\ref{le:block} with the following choices of $h=h(X)$.
\begin{equation}\label{eq:choice}
 \begin{array}{lll}
 \text{general case}& h=(\Lambda(X)/X)^{4/7},
       & Xh^{7/4}=\Lambda(X),\\
 \text{logarithmic case}& h=uH(X)/X, & Xh^{7/4}=u^{7/4}L(X).
 \end{array}
\end{equation}
In the second case take $\Lambda=L$ and $u>0$ fixed. The first
case will prove sharpness in Theorem~\ref{th:power} for $p\ge4$,
the second gives the additional sign and limit assertions in
Theorem~\ref{th:log}. Both have $h\to0$ and $\sqrt Xh\to\infty$.

\ssec{A positive margin}
In the general case keep the model of \eqref{eq:base}.
In the logarithmic case fix $A>0$ and prescribe instead, for $t\ge T$,
\[
 G_0(t)=B(t)-d+A t^{-1/4}\sqrt{\log t}.
\]
Choose $T$ so large that $K=G_0(T)$ is an integer, $3\le K<T/2$,
and use the same $K$ initial atoms at zero and the first $K-1$
positive odd integers as in
Section~\ref{sec:packets}, followed by density $f_0=G_0'$ after $T$.
Write $\mu_0$ for the resulting measure and extend $G_0$ to its
whole cumulative function. In both cases we may arrange
\[
 b/2\le f_0\le b\le1/4\quad(t\ge T),\qquad
 \int_T^\infty |f_0-b|^2\le1 .
\]
In the general case take $A=0$ in this notation. In both cases
$\lambda=\mu_0-\sigma$ has finite total variation, possibly depending
on $A,T$. For the logarithmic case,
\begin{equation}\label{eq:margin}
 P_{\mu_0}(t)-t=(A C_*+o(1))L(t),\qquad
 C_*=c\int_0^1\frac{x^{-1/4}}{\sqrt{1-x}}\dd x>0 .
\end{equation}
Indeed, the cross term is
$c\int_0^t(G_0(v)-B(v))(t-v)^{-1/2}\dd v$.
The constant $-d$ cancels the leading diagonal as before. In the
varying part set $v=tx$ and use dominated convergence. The initial
interval contributes $O_{A,T}(t^{-1/2})$ to this integral and the
self-product of $\lambda$ costs $O_{A,T}(1)$.

\ssec{Aligning the gaps}
Choose $X_1>100T$ sufficiently large and $X_{j+1}\ge X_j^4$,
increasing the scales as needed to have $h(X_j)^{1/4}\le2^{-j}$.
For each such $X$, $f_*(s)=\sqrt Xf_0(Xs)$ differs from $b(s)$ by
$O(A X^{-3/4}\sqrt{\log X})\le h$ on the block. We take
$\nu_X$ of density $X^{-1/2}p_0(t/X)$, with $\tau$ chosen so that
the cumulative mass on the gap is an integer. In fact at its left
end $Xs_\tau$, $s_\tau=\tau+(13+\delta)h$, the cumulative mass is
\[
 G_0(Xs_\tau)+\sqrt X\,h
       \int_{13+\delta}^\infty f_*(\tau+hv)J(v)\dd v.
\]
Use the zero integral of $p_0$ and its formula to the right of
$s_\tau$. This is continuous in $\tau$, and the integral differs
from $c\int_{13+\delta}^\infty J$ by $O(h)$. Thus the total change
from $1$ to $1+h$ is $(c+O(h))\sqrt Xh\to\infty$, as required.
The measures $\nu_X$ have disjoint supports and zero mass.
Put $\mu=\mu_0+\sum_X\nu_X$ and $V_X(t)=\nu_X[0,t]$.

By scaling \eqref{eq:p0}--\eqref{eq:cancel},
\[
 \|\nu_X\|_{\TV}\ll\sqrt X h^{1/4},\quad
 \|V_X\|_\infty\ll\sqrt Xh,\quad
 \|\sigma*V_X+\tfrac12\nu_X*V_X\|_\infty\ll Xh^{7/4}.
\]
At time $t$ only $X\le10t$ matter. The remaining terms for this
block, from $\lambda$, earlier blocks and the diagonal, cost
\[
 O\left(\left(1+\|\lambda\|_{\TV}+\sum_{Y<X}\|\nu_Y\|_{\TV}\right)
              \sqrt Xh\right)
 \ll_{A,T} X^{1/8}\sqrt Xh=o(Xh^{7/4}).
\]
Here $Y\le X^{1/4}$ and $h\gg X^{-3/7}$ eventually.
The bounds sum geometrically over $X\le10t$ by \eqref{eq:env}.
Consequently in the general case $P_\mu(t)-t=O(\Lambda(t))$, while in
the logarithmic case
\begin{equation}\label{eq:continuous}
 |P_\mu(t)-t-A C_*L(t)|\le (C_1u^{7/4}+o(1))L(t)
\end{equation}
with $C_1$ absolute.

Write $\mathcal A=A_\mu$ for the cumulative mass, so $\mathcal A\sim B$. In the logarithmic case
$\sqrt X h^{5/4}=o(1)$, so \eqref{eq:primitive} gives $\mathcal A-B=O(1)$
outside the intervals
\begin{equation}\label{eq:except}
 E_X=[X,X+30uH(X)].
\end{equation}
The eventual bound outside them is absolute. Inside $E_X$, the
extrema of $\I J$ give \eqref{eq:extrema} for $\mathcal A$ in place of $N$.

\ssec{Sampling on two adjacent cells}
The density $f$ of $\mu$ after $T$ satisfies $f(t)\ll t^{-1/2}$,
$f\le1/4$ by increasing $X_1$, and
\begin{equation}\label{eq:f2}
 \int_T^\infty|f-b|^2
 \le 2+2\sum_X\int p_0^2\ll1
\end{equation}
by \eqref{eq:p0}. Here $p_0$ in the sum is the perturbation at
scale $X$. All these bounds are absolute after choosing $X_1$.

For $i\ge K$, the unit-mass cell $I_i=[l_i,r_i]$ runs from the last
point at level $i$ of $\mathcal A$ to the first point at level $i+1$.
No cell contains an open gap, by the integer alignment, and every
cell has length at least four. Since $\mathcal A\sim B$, $r_i/l_i\to1$.
The density has a fixed positive lower multiple of $b$ off the gaps
and ramps. A cell meets at most one late block, whose
ramps have total length $O(Xh^{5/4})$. Put
$J_*(t)=\sqrt t+t^{2/7}\Lambda(t)^{5/7}$. For large $l_i$ this gives
\begin{equation}\label{eq:cells}
 \sqrt{l_i}\ll |I_i|\ll J_*(l_i)
\end{equation}
by \eqref{eq:choice} and doubling. In the logarithmic case the
ramps have total length $o(\sqrt X)$, so
$|I_i|\asymp\sqrt{l_i}$ with eventual absolute constants.

Following Yang and Zhao \cite{YZ}, take independent uniform variables
$U_j$ on $(0,1)$, one for each pair of cells. For $i=K+2j$ choose
\[
 x_i=\mathcal A^{-1}(i+U_j),\qquad x_{i+1}=\mathcal A^{-1}(i+2-U_j)
\]
using the least inverse. Keep the $K$ initial atoms.
The counting function differs from $\mathcal A$ by at most one and each
point has the prescribed marginal law on its cell. Let $S(n)$
be the real pair count. Then
\begin{equation}\label{eq:expected}
 \E S(n)=P_\mu(n)+O(1).
\end{equation}
Indeed different pairs of cells are independent. In the half-labelled
convolution, only a two-cell span containing $n/2$ can have a
nonconstant internal count, and there are at most two such spans.
The diagonal correction uses only the marginal laws.

Let $c_j(n)$ bound the change of $S(n)$ upon varying $U_j$ alone.
We can use
\begin{equation}\label{eq:osc}
 c_j(n)\le15+\operatorname{osc}_{0<U_j<1}
               \bigl(\mathcal A(n-x_i)+\mathcal A(n-x_{i+1})\bigr).
\end{equation}
Each row against the other points differs from the corresponding
cumulative mass by at most three, allowing for the two omitted
points. Count both rows in both states and three internal pairs.
Only $O(\sqrt n)$ coordinates with $l_i\le n$ need be considered.

\ssec{Squared coordinate costs}
Set $T_*(n)=n^{1/4}+n^{-1/200}\Lambda(n)$. We claim
\begin{equation}\label{eq:variance}
 \sum_j c_j(n)^2\ll T_*(n)^2 ,
\end{equation}
with an absolute constant for large $n$ in the logarithmic case.
First, a crude bound for the sum is $O(J_*(n)\log n)$. The
oscillation for each cell is bounded by the mass of its reflection
$n-I_i$. The reflected intervals have disjoint interiors. The
initial atoms contribute $O(K^2)$ to the squared sum. For the
rest use Cauchy--Schwarz, the maximum cell length $O(J_*(n))$ and
$\int_T^n f^2\ll\log n$. If $\Lambda(n)\ge n^{13/50}$ this suffices,
since
\[
 J_*(n)/\Lambda(n)^2 =
 \sqrt n/\Lambda(n)^2 + n^{2/7}/\Lambda(n)^{9/7}
 \ll n^{-1/50}+n^{-1/28}.
\]

Now let $\Lambda(n)<n^{13/50}$. Then
$n^{2/7}\Lambda(n)^{5/7}\le n^{33/70}$, so the cell lengths are
$O(\sqrt n)$. Reflection will give total squared cost $O(\sqrt n)$.
Each span wholly before $n/2$ costs $O(1)$ by the cell lengths and
the complementary density, including the early cells for large $n$.
Mark spans meeting $n/2$ or $n$, and those inside $[n/2,n]$ meeting
a gap, ramp, piece boundary or $[n-\sqrt n,n]$. There are $O(1)$
such spans. At most one late block meets $[n/2,n]$. Its ramps have
total length $o(\sqrt n)$ and at most two spans touch its empty
interval by integer alignment. Even across a gap each point moves
by $O(\sqrt n)$, so each marked span costs $O(n^{1/4}+K)$ by
integration of the density bound.

Each remaining span $I=[l_i,r_{i+1}]$ in $[n/2,n-\sqrt n]$ has
length $\asymp\sqrt n$. On it $f$ is a constant of order $1/\sqrt n$
times $1+O(n^{-1/20})$, by the shape in Lemma~\ref{le:block}
and $h^{1/8}\ll n^{-1/20}$ when $X\asymp n$. Indeed
$\Lambda(X)\ll n^{13/50}$ by doubling. Without a block the claim
follows directly from $f_0$. These estimates have eventual absolute
constants in the logarithmic case, even for fixed large $u$.
The two points move across equal masses in opposite directions, so
the change of their sum is $O(\sqrt n\, n^{-1/20})$.
On $I'=n-I$ put $v=\min I'\ge\sqrt n$. Subtracting the affine
function of slope $b(v)$ from $\mathcal A$ there costs at most
$O(nv^{-3/2}+\int_{I'}|f-b|)$ in oscillation. Hence
\[
 c_j(n)\ll1+n^{-1/20}\sqrt{n/v}+nv^{-3/2}+\int_{I'}|f-b| .
\]
In increasing order the minima satisfy $v_k\gg k\sqrt n$.
The middle two squares sum to $O(n^{2/5}\log n+\sqrt n)$.
The last costs $O(\sqrt n)$ by Cauchy--Schwarz, disjointness and
\eqref{eq:f2}. This proves \eqref{eq:variance}.

\ssec{One realization for all cutoffs}
A direct union bound would introduce a logarithm even when
we need only a finite moment. Group the independent coordinates
by $l_{K+2j}\in[Z,2Z)$ for dyadic $Z$. Reveal these groups in
increasing order and let $\Delta_Z(n)$ denote the change in the
conditional expectation of $S(n)$ on revealing this group.
At each $n$ only finitely many variables enter, and
$\Delta_Z(n)=0$ for $n<Z$.

For all sufficiently large $Z$ the sum of squared costs in this
group is $O(T_*(Z)^2)$ uniformly for $n\ge Z$. Up to $5Z$ use
\eqref{eq:variance} and doubling. Beyond $5Z$ each span ends
before $n/2$ by $\mathcal A\sim B$. The individual cell costs are
$O(1+|I_i|/\sqrt n)$ by the complementary density bound.
There are $O(\sqrt Z)$ cells, with lengths summing to $O(Z)$
and bounded by $O(J_*(Z))$, so the squared sum is
$O(J_*(Z))=O(T_*(Z)^2)$ as before.

Averaging over future choices only decreases the coordinate bounds.
Thus \eqref{eq:bd}, conditionally on any past, gives
$\E\exp(c_1|\Delta_Z(n)|^2/T_*(Z)^2)\le C_2$ for some
$c_1>0,C_2$. By summing expectations, choose interior values for
this group so that
\begin{equation}\label{eq:simultaneous}
 \sum_{n\ge Z}(Z/n)^2\exp(c_1|\Delta_Z(n)|^2/T_*(Z)^2)\ll Z.
\end{equation}
Continue inductively. The finitely many early coordinates have
bounded total effect uniformly in $n$, with a constant depending
on them, by \eqref{eq:osc} and the density bound.

For $Z\le Y$ the average of this exponential without the weights
over $1\le n\le Y$ is $O(Y/Z)$ by \eqref{eq:simultaneous}. With
$c_1/8$ instead of $c_1$ it is $O((Y/Z)^{1/8})$ by concavity.
Divide $S(n)-\E S(n)=\sum_Z\Delta_Z(n)$ by $T_*(Y)$.
For late groups $T_*(Z)/T_*(Y)\le(Z/Y)^{49/200}$ by \eqref{eq:env},
so these ratios have bounded sum, even against $(Y/Z)^{1/8}$. Divide
them by a fixed upper bound on their sum and place the unused weight
at zero. Apply Jensen to $\exp(c_1 t^2/8)$ with these weights and
arguments $\Delta_Z(n)/T_*(Z)$. Absorbing
the early groups by decreasing the constant gives
\begin{equation}\label{eq:subgauss}
 \sum_{1\le n\le Y}\exp\left(c_2\,|S(n)-\E S(n)|^2/T_*(Y)^2\right)
 \ll Y
\end{equation}
for large $Y$ with $c_2>0$. These constants can all be taken
absolute in the logarithmic case. Taking $Y=n$ also gives
$|S(n)-\E S(n)|\ll T_*(n)\sqrt{\log n}\ll L(n)+\Lambda(n)$
eventually.

\ssec{Returning to integers}
Round within each cell to an interior odd integer, moving by at
most two. Bound the new count between $S(n-4)$ and $S(n+4)$ for
$n\ge4$. Our continuous estimates apply at both shifted arguments,
and the rounded counting function differs from $\mathcal A$ by
at most one. In the general case $T_*(Y)\ll\Lambda(Y)$, so
\eqref{eq:expected} and \eqref{eq:subgauss} give
\begin{equation}\label{eq:allmeans}
 \sum_{n\le Y}\exp(c_3 D(n)^2/\Lambda(Y)^2)\ll Y,\qquad
 |D(n)|\ll L(n)+\Lambda(n)
\end{equation}
for some $c_3>0$. Indeed apply the sum bound at $Y+4$ and use
doubling. In particular $M_p(Y)\ll_p\Lambda(Y)$ for every fixed
finite $p$, and also for $p=\infty$ when $\Lambda\gg L$. The aligned
gaps have length $(1+o(1))K_4(X)$ since both $\sqrt X$ and
$Xh^{5/4}$ are $o(Xh)$. This proves the sharpness assertion of
Theorem~\ref{th:power} for $p\ge4$, using the endpoint comparison
of Section~\ref{sec:individual}.

In the logarithmic case we obtain a sequence satisfying
\begin{equation}\label{eq:discrete}
 |D(n)-A C_*L(n)|\le(C_1u^{7/4}+C_3+o(1))L(n)
\end{equation}
with absolute $C_1,C_3$. The aligned gaps have length
$(1+o(1))uH(X)$ and \eqref{eq:extrema} holds. This gives
$G=u$ in the notation of Theorem~\ref{th:log} by \eqref{eq:ratio}.

Choose $A$ sufficiently large. To correct finitely many initial
signs, take $n_*$ beyond all failures and replace the first $n_*+1$
terms by $0,1,3,\ldots,2n_*-1$. This moves terms only to the left.
Pairs with zero or one represent every integer in $[1,n_*]$.
The change in $R(n)$ is bounded uniformly in $n$ since each moved
row crosses only a bounded number of distinct integers. We now have
the positive-margin example of Theorem~\ref{th:log}, with
$A\asymp 1+u^{7/4}$. For the contact example we shall use the freedom
to choose $A$ larger still.

\section{Prescribing contacts without changing the extreme gaps}\label{sec:contacts}

We finish Theorem~\ref{th:log}. Let $N_0,D_0$ refer to the
positive-margin sequence just constructed. For all large $t$ we
have $b_0L(t)\le D_0(t)\le B_0L(t)$ at integers. The lower
constant $b_0$ can be made arbitrarily large. We will delay two
terms and advance a third, almost balancing the total displacement.
The first delay spends most of the available margin. The second,
made well to the left of the first, tests consecutive odd sites
without ever jumping over an occupied site.

For this initial sequence we have
\begin{align}
 N_0(t)-N_0(s)&\ll1+\sqrt t-\sqrt s\qquad(0\le s\le t), \label{eq:localN}\\
 N_0(t)-\alpha\sqrt t&=O(1+V_0(t)),\quad
 \text{and is }O(1)\text{ outside }\bigcup_X E_X. \label{eq:outerN}
\end{align}
The first follows from the density bound and one point per cell.
Outside the exceptional intervals all late gaps are $O(\sqrt t)$
by \eqref{eq:cells}, and the span of any three consecutive late
terms near $t$ is $\gg\sqrt t$ since it contains the middle cell.
These spacing constants and the eventual $O(1)$ in \eqref{eq:outerN}
are absolute. In \eqref{eq:localN} the coefficient of $\sqrt t-\sqrt s$
is absolute as well. Only an additive constant can depend on the
finite prefix, which has no effect on the count sufficiently far out.
All counting functions are extended by zero to negative arguments.

\subsection{One intervention}
Take a large original term $y$ with
$[y-y^{2/3},y+y^{2/3}]$ disjoint from all $E_X$.
Write $\ell=L(y)$ and use a subscript $-$ for the state after
earlier interventions, all strictly below this interval. Suppose
it has nonnegative error, $|N_--N_0|\le3$ and
\begin{equation}\label{eq:prior}
 b_1L(t)\le D_-(t)\le B_1L(t)\quad(t\ge y-2\ell^2),\qquad
 b_1=b_0/2,\quad B_1=B_0+b_0/2 .
\end{equation}
All moves will involve terms within $O(\ell^2)$ of $y$.

\ssec{Finding a small value}
Try moving $y$ to successive vacant odd sites to its right. Stop
at the first trial giving negative error anywhere. Such a trial
occurs by displacement $O(\ell^2)$. At $t=y+\lceil C\ell^2\rceil$
a move beyond $t$ loses exactly $N_-(t-y)=(\alpha\sqrt C+o(1))\ell$
pairs. Take $\alpha\sqrt C=4(1+B_1)$ and use the bounded runs
of occupied odd sites. In particular the first delay is at most
$C\ell^2+O(1)$.

Any failure is at $t\in[y,y+C'\ell^2]$ for sufficiently large
fixed $C'$. Indeed for $t-y\ge C'\ell^2$ the loss is
$O(1+\ell^2/\sqrt{t-y})$ by \eqref{eq:localN}, counting a possible
diagonal separately. Enlarging $C'$ makes it smaller than the
margin, even with the second delay below. Keep the last admissible
position, allowing the original one as a trial. Its error at some
$w\in[y,y+C'\ell^2]$ is $O(1)$, since the next trial moves this
row only $O(1)$ sites and crosses only boundedly many complements.

\ssec{A second delay in steps of two}
Choose an untouched $v\in[y-2\ell^2,y-\ell^2]$ followed by a gap
$\gg\sqrt y$. This is possible since $\ell^2/\sqrt y\to\infty$
and two successive ordinary gaps span $\gg\sqrt y$.
Delay $v$ in steps of two up to the largest even
$d_v\le\ell^{3/2}=o(\sqrt y)$. All these destinations are vacant.
Below $y$ the loss is $O(1+\sqrt{d_v})=o(\ell)$ by
\eqref{eq:localN}, so no failure occurs there.
At $w$ the loss at the final displacement is
\[
 N_-(w-v)-N_-(w-v-d_v)
 =\alpha\bigl(\sqrt{w-v}-\sqrt{w-v-d_v}\bigr)+o(\ell^{1/2})
 \gg\ell^{1/2}.
\]
Indeed $w-v\asymp\ell^2$ and $V_0(O(\ell^2))=o(\ell^{1/2})$.
The earlier delay of $y$ does not affect these complements.
Thus there is a first failing trial of the second row.

Let $n$ be the first deficit in this trial. It lies between $y$
and $y+C'\ell^2<2v$. Throughout $[y,2v)$ this last step loses at
most one pair relative to the preceding admissible position. The
complements are positive odd integers in a half-open interval of
length two. Consequently the failing error is at least $-1$
everywhere. It is zero at $n-1$, equals $-1$ at $n$, and no pair
arrives at $n$. If $n$ is even, the preceding admissible trial has
error zero at $n$ and must contain $n+1$, since the only possible
arrival at this odd site is the pair with zero. Keep that admissible
trial with its contact at $n+1$. If $n$ is odd, keep the failing
trial provisionally, with $n$ vacant.

\ssec{Advancing a term}
Let $t_0$ be the first contact at or above $y$ in the provisional
sequence, searching only below $n$ in the failing case. Let $q$ be
the first vacant odd site after $t_0$, or put $q=n$ if there was
no such contact. Then $q\le n$ in the failing case,
$q>y$ and $q-y=O(\ell^2)$. Indeed at $y$ the first row loses at
most one pair and the second costs $o(\ell)$, and the length of
an occupied run stays bounded.

Let $d'$ denote the total retained rightward displacement, which
is positive by \eqref{eq:prior}. Move the first untouched term
$x\ge q+d'$ to $q$. All rightward destinations are below $q+d'$,
and
\begin{equation}\label{eq:balance}
 0\le x-q-d'\ll\sqrt y
\end{equation}
with an absolute constant by ordinary spacing. Below $q$ the
error is unchanged. At $q$ the pair with zero restores the sign,
giving a contact if $q=n$ in the failing case. At $q+1$ the pair
with one has arrived as well, so the error is strictly positive
from $q+1$ through $x-1$.

At any $t$, the total change relative to the state before this
intervention is
\begin{equation}\label{eq:rows}
 \sum_{a\mapsto b}\{N_-(t-b)-N_-(t-a)\}+O(1),
\end{equation}
summing all moved rows and counting pairs between them and their
diagonals separately. At $t\ge x$ the square-root contribution is
nonnegative. In fact
\[
 \sqrt{t-q}-\sqrt{t-x}\ \ge\
 \sum_{\text{delays }a\mapsto b}(\sqrt{t-a}-\sqrt{t-b}).
\]
Place intervals of lengths $b-a$ consecutively from $q$.
Each starts to the right of its source, so integrate the increasing
function $1/(2\sqrt{t-s})$ and use \eqref{eq:balance}.
By \eqref{eq:outerN} the possible loss is $O(1+V_0(t))=o(L(t))$.
Thus the error remains strictly positive for $t\ge x$.
Each displacement is $O((1+B_1)^2\ell^2)$, by the choice of
$C$ and \eqref{eq:balance}. By \eqref{eq:localN} the absolute
change at any argument is $O((1+B_1)\ell)$ with an absolute
constant for sufficiently late starts.

This creates one or two contacts at or above $y$. Indeed all odd
sites from $t_0$ to $q$ are now occupied when $t_0$ exists.
If $t_0+2<q$, both $(3,t_0)$ and $(1,t_0+2)$ arrive at $t_0+3$,
forcing strict positivity there. It persists along the rest of the
run by pairs with zero and one. If $q=t_0+2$ at most one further
contact is possible. No contact below $y$ was created or removed.

\subsection{The cost of earlier interventions}
Write $W(t)=t/L(t)$ for $t\ge2$. Suppose successive starts $z$ are
separated by at least $P W(z)/2$ for a fixed $P>0$. They begin
sufficiently far out, so the modified intervals are disjoint and
$|N_--N_0|\le3$ throughout. We claim that for any proposed next
start $y$ with this spacing and all $t\ge y-2L(y)^2$,
\begin{equation}\label{eq:past}
 |D_-(t)-D_0(t)|\le C_4(1+L(t)/P)+o(L(t))
\end{equation}
with $C_4$ absolute. The remainder is uniform in the history for
fixed parameters, which include $A,u,P$.

Sum \eqref{eq:rows} over earlier starts $z$, replacing each
counting function by $N_0$ at bounded cost per intervention.
For $z>t/2$ the distances $r=t-z$ in increasing order satisfy
$r_j\gg j P W(t)$, since $L(y)^2=o(W(y))$. For $z\le t/2$ we
have $r\ge t/2$. Thus all the arguments of $N_0$ tend uniformly
to infinity. Expand the square roots about $r$. The constant
terms cancel. By \eqref{eq:balance} the unmatched displacement
is $O(\sqrt z)$ with absolute constant, and each argument differs
from $r$ by $O(L(z)^2)=o(r)$. The cost from the square roots is
\begin{equation}\label{eq:taylor}
 O(\sqrt{t/r})+O_{A,u}(L(t)^4/r^{3/2}).
\end{equation}

There are $O(L(t)/P)$ starts up to $t$, by summing
$O(1+L(s)/P)$ on dyadic intervals $[s,2s]$ and starting beyond
$L(s)\ge P$. The first term of \eqref{eq:taylor} therefore sums
to $O(1+L(t)/P)$ with an absolute constant, using
$\sum_{j\le m}j^{-1/2}\le2\sqrt m$ in the second half.
The second sums to $O_{A,u,P}(L(t)^4/W(t)^{3/2})=o(1)$,
by the distance bounds, including the first half.

The remaining contributions are bounded by an absolute constant
per intervention except when an argument belongs to $E_X$.
For each such $X\le t$ the corresponding starts lie in an interval
of length $O_{A,u}(H(t)+L(t)^2)=O_{A,u}(H(t))$. Every interval of
large length $s$ contains $O(1+L(s)/P)$ starts. Use the bound up
to $2s$ and monotonicity of $W$ thereafter. There are only
$O(1+\log\log t)$ exceptional scales. By \eqref{eq:outerN} the
exceptional cost is at most a fixed multiple of
\[
 (1+\log\log t)(1+L(H(t)))(1+V_0(t))=o(L(t)),
\]
since $1/7+1/14<1/4$. This proves \eqref{eq:past}. In particular
the constants that depend on the chosen margin have entered only
the remainder.

\subsection{Placing the contacts}
Fix $P=4/c_0$. Choose $A$ a sufficiently large absolute multiple
of $1+u^{7/4}+c_0$. By \eqref{eq:discrete} we may take
$b_0=A C_*/2>4C_4/P$ and $B_0=2A C_*$ in the initial sequence. For large integers
$j$ define $Y_j$ by $4L(Y_j)=jP$. We have
$Y_{j+1}-Y_j\sim P W(Y_j)$ since $Y_{j+1}/Y_j\to1$ and
$(4L)'(t)=(1+2/\log t)/W(t)$.

At a chosen level $j$ select an original term $y$ between $Y_j$
and $Y_j+Y_j^{2/3}\log Y_j$ with the required exclusion on both
sides of $y$. At most one enlarged exceptional interval meets this
range and excludes length $O_u(Y_j^{2/3}+H(Y_j))$. The remaining
space suffices by ordinary spacing. If the intervention creates
$r\in\{1,2\}$ contacts, continue at level $j+r$. Successive starts
are separated by between $P W(y)/2$ and $3P W(y)$, so
\eqref{eq:past} guarantees \eqref{eq:prior} inductively by starting
late enough. Every change preserves nonnegativity. At any large
$t$ take the last stage with $y-2L(y)^2\le t$. Its cost is $O((1+B_1)L(t))$, as $y\le2t$.
Subsequent stages have no effect. Thus the limiting sequence has
\[
 M\ll 1+u^{7/4}+c_0
\]
with an absolute constant.

The contact count before an intervention differs from its level
index by a fixed constant. Each new contact $a$ satisfies
$4L(a)=jP+o(1)$. The index steps are bounded by two, giving
$c_0L(x)+O(1)$ contacts and the stated waiting time. The aligned
gaps are untouched, and changing the counting function by at most
three preserves \eqref{eq:extrema}. Equation \eqref{eq:ratio}
then gives the required limsup for the gaps. This completes
Theorem~\ref{th:log}.\hfill$\square$

\clearpage
\section*{Use of AI and formal verification}
The author selected the research questions, designed and iteratively refined
the AI-assisted research methodology, directed the investigation, and
established the evaluation and verification criteria.

Mathematical exploration, discovery, proof development, Lean 4
formalization, and manuscript preparation were carried out by AI systems
under the author’s direction. OpenAI GPT-6.3 Astra served as the principal
research model.

The principal mathematical results are accompanied by machine-checked
formal proofs, with verification procedures. The mathematical derivations
have not been independently verified by the author or external human
reviewers. This preprint has not undergone peer review.

\ssec{Scope of formal verification}
The machine-checked results are the inverse estimates and upper bounds.
The accompanying Lean~4 project proves Theorem~\ref{th:inverse}
for both profiles, the tail bound \eqref{eq:tail}, the necessity
of the two constraints in \eqref{eq:profile} up to constants, and
the upper bounds of Theorems~\ref{th:power} and~\ref{th:log},
including $G\le4\Delta/\alpha$. It also proves the
little-oh implications from \eqref{eq:little} and from convergence
of the normalized error for $p>4$. The formal proof uses finite
averages over roots of unity for the circle estimates.
Theorem~\ref{th:profile}, Corollaries~\ref{co:simultaneous}
and~\ref{co:follow}, the disjoint-interval extension and all extremal
constructions, including the prescription of contacts, have written
proofs only.

To build the proofs and inspect the statements and their axiom
dependencies, run the following commands in the supplied Lean project.
\begin{verbatim}
  lake build
  lake env lean -s65536 -DwarningAsError=true Audit.lean
\end{verbatim}

\end{document}